\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Half-Line of Hilbert-Kunz Multiplicities in Dimension 79},
 pdfauthor={Sayed Barez},pdfsubject={Commutative algebra and Frobenius powers of maximal ideals}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\newcommand{\HK}{e_{\mathrm{HK}}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\m}{\mathfrak m}
\newcommand{\one}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\dHK}{\mathcal E}
\newcommand{\pair}[2]{J_{#1}\otimes J_{#2}}
\newcommand{\ZZ}{\mathbb Z_p}
\newcommand{\vect}{\boldsymbol u}
\allowdisplaybreaks[1]
\title{\LARGE A Half-Line of Hilbert--Kunz Multiplicities\\[3pt] in Dimension 79}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every real number $x\ge 119$ occurs as the Hilbert--Kunz multiplicity of the maximal ideal of a complete normal local hypersurface of dimension $79$ over $\mathbb F_{11}$. In dimension $78$ the same conclusion holds for $x\ge 123$. We construct a family of split cubics whose Frobenius colengths recover successive digits of a parameter in $\mathbb Z_{11}$. A formula for products sharing two variables makes the contributions of eighteen such cubics additive. Their sum fills an interval, and binomial factors place this interval at the prescribed value. The equations are formal power series. After any finite jet of a constructed equation is fixed, the attainable multiplicities still contain a nondegenerate interval containing its value.
\end{abstract}

\section{Introduction}

For a Noetherian local ring $(R,\m)$ of characteristic $p>0$ and dimension $d$, write
\[
 \HK(R)=\lim_{q=p^e\to\infty}
 \frac{\length_R(R/\m^{[q]})}{q^d},
 \qquad \m^{[q]}=(a^q\mid a\in\m).
\]
Monsky proved the existence of the limit \cite{Mon}. We ask how much of the real line it can occupy when the residue field, dimension and embedding dimension are fixed and the defining ideal is principal.

\begin{thm}\label{thm:main}
Let $K=\F_{11}$. For either pair
\[
                 (d,T_0)=(79,119)\quad\text{or}\quad(78,123)
\]
and each real $x\ge T_0$, there is a series $f\in\m^2$ in
$S=K[[X_0,\ldots,X_d]]$, with $\m=(X_0,\ldots,X_d)$, such that
$S/(f)$ is a normal domain and $\HK(S/(f))=x$.

One can choose $f$ so that for every $L\ge1$ the values
\[
 \bigl\{\HK(S/(f'))\mid f'\in\m^2,\ f'\equiv f\bmod\m^{L+1},
            \ S/(f')\text{ a normal hypersurface domain}\bigr\}
\]
contain a closed interval of positive length containing $x$.
\end{thm}

The distinction between a series and a polynomial is essential. There are only countably many polynomial equations over $K$. In our equations a sequence of coefficients at increasing orders controls the value of the limit. In particular, one can keep any finite initial segment of the Hilbert--Kunz function unchanged while varying its leading coefficient over an interval. Indeed, for a given $q$ the ideal $(X_0^q,\ldots,X_d^q)$ contains $\m^{(d+1)(q-1)+1}$.

The question of possible values also arises for general primary ideals. For example, Das, Landsittel and Pham \cite{DLP} obtain a transcendental multiplicity for a homogeneous primary ideal in a normal graded domain over an uncountable algebraically closed field of characteristic greater than two. Here the ideal is always the maximal ideal and all coefficients lie in the prime field.

\paragraph{Plan of the proof.}
The equation before the final change of variables has the form
\[
 z^D+\prod_i g_i(Y^{a_i}Z^{b_i}).
\]
The series $g_i(T)$ each use a separate set of additional variables. The two shared variables are responsible for a quadratic expression in the Smith exponents of multiplication by the factors. Its mixed terms depend only on the orders of the factors after the additional variables are set to zero. Thus variations of the individual second moments add exactly.

We compute these variations for a split cubic by studying the three values of a homogeneous polynomial at its roots. An exceptional determinant records congruences to an $11$-adic integer. A decomposition into Jordan blocks, in the spirit of Han and Monsky \cite{HM}, turns these congruences into a convergent real expansion. Eighteen choices of scale make its range an interval. Four or five binomials then suffice to move this small interval across $[T_0,11T_0]$. The last step multiplies values by powers of $11$ and ensures normality.

\section{A product formula with two shared variables}

Throughout, set
\[
 p=11,\qquad K=\F_p,\qquad m=p^4,\qquad b=pm=p^5,\qquad D=(p+1)m=175692.
\]
For variables $\mathbf X=(X_1,\ldots,X_u)$ let
$\cA_q(\mathbf X)=K[[\mathbf X]]/(X_1^q,\ldots,X_u^q)$.
We call this the $q$-box. For $0\ne G\in(\mathbf X)$ put
\[
 \dHK(G)=\HK\bigl(K[[z,\mathbf X]]/(z^D+G)\bigr),\qquad
 S_q(G)=q^{-u}\rk_K(G^j:\cA_q(\mathbf X)\to\cA_q(\mathbf X)),
 \quad j=\lceil q/D\rceil .
\]

\begin{lem}\label{lem:rank}
The limit of $S_q(G)$ exists and
$\dHK(G)=D(1-\lim_q S_q(G))$.
\end{lem}
\begin{proof}
For $q\ge D$ the shift by $z^D$ on $K[z]/z^q$ has $D$ chains of lengths
$\lfloor q/D\rfloor$ or $j$. A chain of length $a$ contributes
$\dim_K\cA_q(\mathbf X)/(G^a)$ to the colength, by setting the chain variable equal to $-G$. Changing $a$ by one costs at most
$\dim_K\cA_q(\mathbf X)/(G)=O_G(q^{u-1})$ by multiplication by the smaller power. To see the bound, choose the first monomial $\mathbf X^\alpha$ of $G$ in degree lexicographic order. For $q$ large, its $\prod_i(q-\alpha_i)$ surviving monomial translates give independent translates of $G$ in the box. Replacing all lengths by $j$, dividing by $q^u$ and applying the existence theorem \cite{Mon} proves the assertion.
\end{proof}

Let $\mathbf X_i$ be pairwise disjoint lists of variables, disjoint also from $Y,Z,z$. Suppose
\[
 g_i(T)\in K[[T,\mathbf X_i]],\qquad
 g_i(T)|_{\mathbf X_i=0}=T^{d_i},\qquad d_i\ge1.
\]
On $\cA_q(\mathbf X_i)[[T]]$ take the Smith form over $K[[T]]$ of multiplication by $g_i(T)^j$. Write $L_i$ for a uniformly sampled exponent of $T$ on the diagonal, including zero exponents and counting multiplicities. Take these samples independently. Ordering the monomials by degree in $\mathbf X_i$ gives a triangular matrix with constant diagonal $T^{d_i j}$. Taking the determinant gives
\begin{equation}\label{eq:mean}
                         \E L_i=d_i j.
\end{equation}

\begin{prop}\label{prop:product}
For positive integers $a_i,b_i$ write
\[
 G=\prod_i g_i(Y^{a_i}Z^{b_i}),\qquad A=\sum_i a_i d_i,\qquad B=\sum_i b_i d_i.
\]
Suppose for all sufficiently large $q$ and every choice of the Smith exponents that
\begin{equation}\label{eq:cap}
                        \sum_i a_iL_i\le q,\qquad \sum_i b_iL_i\le q.
\end{equation}
Then $V_i=\lim_q D\,\E[(L_i/q)^2]$ exists, $V_i\ge d_i^2/D$, and
\begin{equation}\label{eq:product}
 \dHK(G)= A+B-\frac{AB}{D}
      -\sum_i a_i b_i\left(V_i-\frac{d_i^2}{D}\right).
\end{equation}
In particular $\dHK(g_i(YZ))=2d_i-V_i$.
\end{prop}
\begin{proof}
Over $\cA_q(Y,Z)$ the matrix for $G^j$ is the tensor product of the individual matrices after the indicated substitutions. The changes of basis in each Smith form specialize to invertible matrices because the substituted monomials are nilpotent. A resulting diagonal entry is
$Y^{\sum_i a_iL_i}Z^{\sum_i b_iL_i}$. Its rank on the common box, divided by $q^2$, gives
\[
 S_q(G)=\E\left[\left(1-\frac{\sum_i a_i L_i}{q}\right)
                     \left(1-\frac{\sum_i b_i L_i}{q}\right)\right]
\]
under \eqref{eq:cap}. Since $L_i\le q$, we may first use the formula for $g_i(YZ)$ alone. Lemma~\ref{lem:rank} and \eqref{eq:mean} give existence of $V_i$ and the single-factor formula. The lower bound follows by squaring the mean. For $i\ne k$ independence gives $\E(L_iL_k)=\E L_i\,\E L_k$. Expansion gives \eqref{eq:product}.
\end{proof}

\section{A cubic that records a binary sequence}

\subsection{A formal arc}

Given $\eta=(\eta_i)_{i\ge1}\in\{0,1\}^{\mathbb N}$, we construct $\xi\in\ZZ$ with least residues $\rho_i$ modulo $p^i$ satisfying
\[
 \rho_i\equiv
 \begin{cases}3\pmod {10}&\text{if }\eta_i=1,\\
               5\pmod {10}&\text{if }\eta_i=0.
 \end{cases}
\]
Start with $\rho_1=3$ or $5$. At step $i>1$ add to $\rho_{i-1}$ the unique multiple of $p^{i-1}$ with multiplier in $\{0,\ldots,9\}$ giving the required residue, using $p\equiv1\bmod 10$. Induction gives
$3\le\rho_i\le p^i-3$.

Write $\alpha=2+t$. For a principal unit $1+w$ with $w\in tK[[t]]$ we take its $\xi$-th power by continuity from integer exponents. This is well defined since $(1+w)^{p^i}=1+w^{p^i}$. Let $\beta=\beta_\eta(t)$ be the series with constant term $8$ satisfying
\begin{equation}\label{eq:arc}
 \bigl[2^3(\alpha/2)^\xi-1\bigr](\beta-1)
 =\bigl[8^3(\beta/8)^\xi-1\bigr](\alpha-1).
\end{equation}
The constant terms agree, and the derivative of the left side minus the right side with respect to $\beta$ at $(t,\beta)=(0,8)$ is $7-8^2\rho_1\ne0$ in $K$. Solving coefficient by coefficient gives a unique solution. In particular
\[
 \beta=8+\gamma t+O(t^2),\qquad
 \gamma=\frac{7(7-2^2\rho_1)}{7-8^2\rho_1}
 =\begin{cases}10&\rho_1=3,\\5&\rho_1=5.\end{cases}
\]
If two sequences agree through position $i$, their solutions agree modulo $t^{p^i}$, by the same recursion.

For $d\in\Z$ let
\[
 W(d)=(\alpha^d-1)(\beta-1)-(\beta^d-1)(\alpha-1).
\]
We use $v_p(0)=+\infty$ and $\ord_t(0)=+\infty$.

\begin{lem}\label{lem:orders}
If $d$ is outside the residues $0,1,3$ modulo $10$, then $W(d)$ is a unit. On the three remaining residues,
\[
 \ord_t W(d)=p^{v_p(d-\xi_a)},\qquad
 d\equiv a\pmod {10},\qquad (\xi_0,\xi_1,\xi_3)=(0,1,\xi).
\]
\end{lem}
\begin{proof}
At $t=0$ the expression is $7(2^d-1)-(8^d-1)$. Testing $0\le d<10$ gives precisely the indicated zeros. For $a=0,1$ subtract the identity $W(a)=0$. For $a=3$ subtract \eqref{eq:arc} with both sides moved to the left. The resulting expression is
\[
 2^a(\alpha/2)^{\xi_a}\bigl((\alpha/2)^{d-\xi_a}-1\bigr)(\beta-1)
 -8^a(\beta/8)^{\xi_a}\bigl((\beta/8)^{d-\xi_a}-1\bigr)(\alpha-1).
\]
It vanishes for $d=\xi_a$. Otherwise write $d-\xi_a=p^h u$ with $u\in\ZZ^\times$. The first possible nonzero term has degree $p^h$ and coefficient
$\bar u(7\cdot 2^{a-1}-\gamma 8^{a-1})$, since Frobenius fixes $K$. The factor in parentheses is nonzero for each $a=0,1,3$ and both $\gamma=10,5$.
\end{proof}

\subsection{The four maps between homogeneous pieces}

Fix an integer $m\le h\le pm$ and substitute $t=t_0^{ph}$. In this subsection let
$C=K[[t_0]]/(t_0^q)$, let $\vect=(1,\alpha,\beta)^{\mathsf t}$, and regard $x,y$ as indeterminates. Put
\[
 F(x,y)=\prod_{u\in\{1,\alpha,\beta\}}(y-ux),\qquad
 \nu(d)=\min\{q,ph\ord_t W(d)\}.
\]
For $r\ge1$ write $M=C[x,y]/(x^r,F)$. Give $x,y$ degree one and elements of $C$ degree zero.

\begin{lem}\label{lem:layers}
For $a\ge0$,
\[
 \dim_K M/y^a M=q\sum_{i=1}^{\min(3,r)}\min(a,r+4-2i)+E(r,a).
\]
For $r=1$ the correction $E$ vanishes. For $r\ge2$ it is given by
\[
\begin{array}{c|cccc}
a&r+1&r&r-1&\text{all other }a\\ \hline
E(r,a)&\nu(r+1)&2\min(\nu(r),\nu(r+1))&\nu(1-r)&0 .
\end{array}
\]
\end{lem}
\begin{proof}
Before imposing $x^r=0$, evaluation on the three points $(1,u)$ identifies degree $j$ modulo $F$ with
\[
 U_j=\langle \one,\vect,\ldots,\vect^{\min(j,2)}\rangle_C\subseteq C^3
 \quad(j\ge0),\qquad U_j=0\quad(j<0).
\]
Here powers are coordinatewise. The identification follows from division by the monic cubic in $y$ and the invertible Vandermonde matrix of the three roots. Thus $M_j=U_j/U_{j-r}$ and the map to $M_{j+a}$ is multiplication by $\vect^a$.

If every map had the maximum possible $K$-rank, the cokernel dimension would be the sum in the statement including the factor $q$. Indeed, the basis $x^i y^k$ with $0\le i<r$, $0\le k<3$ shows that the degrees where $\rk_C M_j\ge i$ form the interval $[i-1,r+2-i]$ for $1\le i\le\min(3,r)$. Shifting by $a$ leaves $\min(a,r+4-2i)$ degrees of that interval uncovered.

For $r=1$ we have $M=C[y]/y^3$. Suppose $r\ge2$. A map with $U_j=C^3$ is surjective since each root is a unit. If $U_{j+a-r}=0$ the map is a split injection, as the source is a direct summand of $C^3$ and multiplication by $\vect^a$ is invertible there. Ignoring zero layers leaves just $j=0,1$ and $j+a=r,r+1$.

The map from $0$ to $r+1$ is a scalar given up to a unit by
$\det(\one,\vect,\vect^{r+1})=-W(r+1)$. From $1$ to $r$ the columns are $\vect^{r-1},\vect^r$ modulo $\one$. Multiplying the three rows of the augmented determinant by the corresponding coordinates of $\vect^{1-r}$ gives, up to a unit, $W(1-r)$. At least one matrix entry is a unit since consecutive powers of $\vect$ cannot both be scalar modulo $t_0$.

For $0$ to $r$, write $\vect^r=c_0\one+c_1\vect+c_2\vect^2$. The coordinates $c_1,c_2$ generate the ideal of $W(r),W(r+1)$, since division by $W(2)$ gives $c_2$ and $c_1+(1+\alpha+\beta)c_2$, respectively. From $1$ to $r+1$ the same two determinants give the row entries up to a common unit. A scalar of order $v$ loses $\min(q,v)$ dimensions of image. Row or column reduction takes the smaller loss, and elimination at a unit entry in the square case leaves the determinant loss. Adding these four losses proves the formula.
\end{proof}

The middle correction is independent of $\eta$. By Lemma~\ref{lem:orders} two consecutive orders can both be positive only at residues $0,1$ in that order. These involve $\xi_0,\xi_1$ alone.

\begin{lem}\label{lem:complement}
Let $P$ be a power of $p$, $1\le r\le P$, $s\ge1$, $s'=\min(s,3P)$ and $a=3P-s'$. Then
\[
 \dim_K C[x,y]/(x^r,y^s,F^{P-1})=q(rs'-3r)+\dim_K M/y^a M .
\]
\end{lem}
\begin{proof}
In $(C[x]/x^r)[y]$ we have $F^P=y^{3P}$, which allows replacement of $s$ by $s'$. Multiplication by $F^{P-1}$ embeds $M$ in $C[x,y]/(x^r,y^{3P})$ by cancellation of a monic polynomial. The kernel of projection from this larger box to the one with $y^{s'}=0$ is the annihilator of $y^a$. On the embedded copy of $M$ the projected image therefore has dimension $\dim_K y^aM=3rq-\dim_K M/y^a M$. Subtract from $qrs'$.
\end{proof}

\subsection{The contribution at each Frobenius power}

Now make the substitutions
\[
 x=(x_1x_2)^{pm},\qquad y=YZ,\qquad t=t_0^{ph},\qquad \kappa=h/m.
\]
For $P=p^n$, $n\ge1$, take $q=pmP$ and define
\[
 H_n(\eta,h)=q^{-5}\dim_K\cA_q(x_1,x_2,Y,Z,t_0)/(F(x,YZ)^{P-1}).
\]
Write $\Delta$ for the value at one sequence minus that at another, keeping $h$ fixed.

\begin{prop}\label{prop:finite}
For all $n\ge1$,
\begin{equation}\label{eq:finite}
 \Delta H_n=\frac{4}{m^2p^2P^5}\sum_{i=1}^n d_{ni}\Delta\eta_i,\qquad
 d_{ni}=\begin{cases}
 \kappa(p^i-p^{i-1})&i<n,\\
 p^i-\kappa p^{i-1}&i=n.
 \end{cases}
\end{equation}
\end{prop}
\begin{proof}
Separate the powers of $x_1,x_2$ by their residues modulo $pm$. For each of the $(pm)^2$ residue pairs the shift by $x$ runs along diagonals of a $P$ by $P$ square. There are two chains of each length $1\le r<P$ and one of length $P$. For $YZ$ the identical count holds with $q$ in place of $P$. A pair of lengths $r,s$ gives precisely the module in Lemma~\ref{lem:complement}.

By Lemmas~\ref{lem:orders} and \ref{lem:layers}, the only varying terms are $\nu(r+1)$ when $s=3P-1-r$ and $\nu(1-r)$ when $s=3P+1-r$, each restricted to arguments congruent to $3$ modulo $10$. Both lengths $s$ lie strictly between $0$ and $q$. The endpoints $r=P$ have residues $2,0$ for the respective arguments. The omitted values at $r=0,1$ also give no contribution. In particular the positive argument $3$ already contributes at $r=2$. Up to a term independent of the sequence, the unnormalized colength is
\begin{equation}\label{eq:sum}
 4(pm)^3
 \sum_{\substack{1-P\le d\le 1+P\\d\equiv3\bmod 10}}
              \min\bigl(P,\kappa p^{v_p(d-\xi)}\bigr).
\end{equation}
Here the two chain multiplicities give $4(pm)^2$ and truncating the order contributes the additional factor $pm$.

For $1\le i\le n$, the integers in the indicated range with $d\equiv\xi\bmod p^i$ are precisely
\[
 d=\rho_i+p^i j,\qquad -P/p^i\le j<P/p^i,
\]
by the bounds on $\rho_i$. Since $P/p^i\equiv1\bmod 10$, these $j$ consist of complete periods modulo $10$ with extra residues $-1,0$. The number of extra terms satisfying $d\equiv3\bmod10$ is one for $\rho_i\equiv3$ and zero for $\rho_i\equiv5$. This number is $\eta_i$.

Finally, the summand of \eqref{eq:sum} is $\kappa$ plus the sum of $d_{ni}$ over $i\le n$ with $d\equiv\xi\bmod p^i$. Indeed $1\le\kappa\le p$, so the last increment is truncated at $P$. Taking differences and dividing by $(pmP)^5$ gives \eqref{eq:finite}.
\end{proof}

\section{From cubic powers to an interval}

The factor using the four variables $x_1,x_2,t_0,v$ is
\begin{equation}\label{eq:cubic}
 g_{\eta,h}(T)=F(x,T)+v^{pD},\qquad
 F(x,T)=(T-x)(T-\alpha x)(T-\beta_\eta x).
\end{equation}
For $q=pmP$ the private box in these four variables has $x^P=v^{pDP}=0$. Consequently $g_{\eta,h}(T)^P=T^{3P}$ in that box. Since $j=\lceil q/D\rceil\le P$, every Smith exponent of $g_{\eta,h}(T)^j$ is at most $3P$. Proposition~\ref{prop:product} with one factor applies, and by \eqref{eq:mean}
\begin{equation}\label{eq:boundV}
  \dHK(g_{\eta,h}(YZ))=6-V_{\eta,h},\qquad
  \frac9D\le V_{\eta,h}\le \lim_q D\,\frac{3P}{q}\frac{3j}{q}=\frac9{pm}.
\end{equation}

\subsection{Two complementary Jordan blocks}

Let $J_i=K[u]/(u^i)$ for $i>0$ and $J_0=0$. Tensor products here are over $K$, with $u$ acting by the sum of the two nilpotent operators. Write $a(N)$ for the integer nearest to $N/(p+1)$ when $N$ is a power of $p$. There are no ties since $p^e\equiv\pm1\bmod(p+1)$. For $N\ge p$ the two unrounded fractions add to $N/p$, so
\[
                     a(N)+a(N/p)=N/p.
\]

\begin{lem}\label{lem:jordan}
For $P=p^M$, $M\ge1$, the lengths in $\pair{P-a(P)}{a(P)}$ are
\[
 P-P/p^n\quad\text{with multiplicity}\quad
 c_{M,n}=2a(P/p^{n-1})-P/p^n,\qquad 1\le n\le M,
\]
where a term of multiplicity zero is omitted.
\end{lem}
\begin{proof}
For $0\le i,j\le N$ and $N$ a power of $p$, the change $u=x+y$ in $K[x,y]/(x^N,y^j)$ gives $\pair{N}{j}\cong J_N^{\oplus j}$, since $x^N=u^N-y^N$. Tensoring the quotient $J_N\to J_i$ gives an exact sequence
\[
 0\longrightarrow \pair{N-i}{j}\longrightarrow J_N^{\oplus j}
          \longrightarrow \pair{i}{j}\longrightarrow 0.
\]
The target has $\min(i,j)$ blocks by setting $x+y=0$. If their lengths are $\lambda_1,\ldots,\lambda_j$, padded with zeros, the kernel has lengths $N-\lambda_1,\ldots,N-\lambda_j$, dropping zeros. Indeed, over $K[u]/u^N$ lift cyclic generators of the target to the free module. They are independent modulo $u$, hence extend to a basis. Subtract combinations of the lifts from the added basis vectors to make their images zero. In these coordinates the kernel is a sum of the ideals $(u^{\lambda_i})$.

Complementing both factors therefore preserves the list of lengths strictly between $0$ and $N$. Apply this with ambient length $N/p$ to $J_{a(N)}^{\otimes2}$. The complementary factors have length $a(N/p)$. Comparing dimensions determines the difference in free summands and gives
\[
 J_{a(N)}^{\otimes2}\cong
 J_{N/p}^{\oplus(2a(N)-N/p)}\oplus J_{a(N/p)}^{\otimes2}.
\]
Iterate from $P$ down to $a(1)=0$. Finally complement just one factor in ambient length $P$. The square has exactly $a(P)$ blocks, so no zero padding occurs. This gives the displayed list.
\end{proof}

\begin{prop}\label{prop:series}
Let
\[
 c=\frac{4(p^2-1)(p-1)}{p^3(1-p^{-6})},\qquad
 w(\kappa)=\frac{p-\kappa}{p-1}(1-p^{-6})+\kappa p^{-6}.
\]
For fixed $h$ we have
\begin{equation}\label{eq:series}
 \Delta\dHK(g_{\eta,h}(YZ))=
       \frac{c}{m}w(h/m)\sum_{i\ge1}\Delta\eta_i\,b^{-i}.
\end{equation}
\end{prop}
\begin{proof}
Compute the colength for $z^D+v^{pD}+F$ at $q=pmP$ with $P=p^M$. The shifts by $z^D$ and $v^{pD}$ have $D$ and $pD$ chains for $q$ sufficiently large. Their lengths round $pP/(p+1)$ and $P/(p+1)$, respectively. Replace them by $P-a(P)$ and $a(P)$.

For each pair this changes the colength by at most $2q^5$. In fact shortening one chain by one gives a surjection whose kernel is the last layer tensored with the other chain and the five-variable box. On this kernel the sum operator is the remaining shift plus $F$, with cokernel of dimension at most $q^5$ by elimination of that shift. Right exactness of cokernels bounds the change. There are $pD^2$ pairs, independent of $q$, and the normalization is $q^6$.

A chain of length $P-P/p^n$ from Lemma~\ref{lem:jordan} imposes the relation $F^{P-P/p^n}=0$. Put $P'=p^n$ and $l=P/P'$. This relation is $(F^{P'-1})^l=0$. Splitting the five variables into residue classes of exponents modulo $l$ gives $l^5$ copies of the smaller box of width $pmP'$ with relation $F^{P'-1}=0$, since $l$ is a power of $p$ and all coefficients are in $K$. Its normalized colength is $H_n(\eta,h)$. Hence
\begin{align}
 \dHK(g_{\eta,h}(YZ))
 &=\lim_{M\to\infty}\frac{pD^2}{q}
                   \sum_{n=1}^{M} c_{M,n} H_n(\eta,h) \notag\\
 &=m(p^2-1)\sum_{n\ge1}p^{-n}H_n(\eta,h).\label{eq:average}
\end{align}
Indeed $c_{M,n}=\frac{p-1}{p+1}Pp^{-n}+O(1)$ uniformly in $n$ and $0\le H_n\le1$, so the total error from the multiplicities is $O_D(M/q)$.

Substitute \eqref{eq:finite} from Proposition~\ref{prop:finite} into the difference of \eqref{eq:average}. For fixed $i$ the coefficient of $\Delta\eta_i$ is
\[
 \frac{4(p^2-1)}{mp^2}\sum_{n\ge i}p^{-6n}d_{ni}
 =\frac{4(p^2-1)}{mp^3}p^{-5i}
 \left(p-\kappa+\frac{\kappa(p-1)p^{-6}}{1-p^{-6}}\right).
\]
The coefficients are summable, which justifies the rearrangement and proves \eqref{eq:series}.
\end{proof}

\subsection{Eighteen independent sequences}

For $1\le i\le18$ define
\[
 e_i=\min\{10m,\,2^i-1-6\lfloor 2^i/128\rfloor\},\qquad
 h_i=pm-e_i,\qquad w_i=w(h_i/m).
\]
The affine function $w$ takes values $1$ and $1/b$ at $1$ and $p$, so
\[
                  w_i=\frac1b+\left(1-\frac1b\right)\frac{e_i}{10m}.
\]
Set $W_*=\sum_{i=1}^{18} w_i$. We use one copy of \eqref{eq:cubic} for each $h_i$, with sequence $\eta^{(i)}$ and separate variables.

\begin{prop}\label{prop:interval}
In \eqref{eq:product}, give these eighteen factors $(a_i,b_i)=(1,1)$ and fix all other factors. As the sequences vary, the right side fills a closed interval of length
\begin{equation}\label{eq:width}
                    \Lambda=\frac{cW_*}{m(b-1)}>\frac{100}{D^2}.
\end{equation}
After fixing the first $L$ bits of each sequence the length is $b^{-L}\Lambda$.
\end{prop}
\begin{proof}
By \eqref{eq:boundV} and Proposition~\ref{prop:series}, the difference from the value with all bits zero is
\[
                   \frac{c}{m}\sum_{n\ge1} b^{-n}
                         \sum_{i=1}^{18}w_i\eta^{(i)}_n .
\]
The following rational calculations give the required overlap.
\begin{align*}
 \max_{1\le i\le18}\left(w_i-\sum_{j<i}w_j\right)
  &=\frac{38066}{2357947691}
    <\frac{580174373}{34522497785050}=\frac{W_*}{b-1},\\
 D^2\Lambda&=\frac{111393479616}{871779755}>100 .
\end{align*}
For clarity, the integers $e_i$ used here are
\[
 \begin{gathered}
 1,\ 3,\ 7,\ 15,\ 31,\ 63,\ 121,\ 243,\ 487,\ 975,\ 1951,\ 3903,\\
 7807,\ 15615,\ 31231,\ 62463,\ 124927,\ 146410 .
 \end{gathered}
\]

List the subset sums $s_j$ of the $w_i$ in binary counting order with the first weight least significant. A carry to position $i$ changes the sum by $w_i-\sum_{k<i}w_k$. In particular every upward step is less than $W_* /(b-1)$. The intervals $[s_j,s_j+W_* /(b-1)]$ cover $[0,W_*+W_* /(b-1)]$. For a point in $(0,W_*]$ take the first sum reaching or exceeding it. The preceding interval contains the point because of the upward step bound. The last interval covers the part above $W_*$.

Dividing by $b$ shows that any point of $[0,W_* /(b-1)]$ has a first digit leaving a rescaled remainder in the same interval. Iteration gives the entire expansion since the remaining error tends to zero. Fixing prefixes translates and rescales this interval, as asserted.
\end{proof}

\section{Placing the interval}

\subsection{Consecutive binomial exponents}

For $N\ge1$ consider $g(T)=T+X^N$ and denote its second moment $V$ from Proposition~\ref{prop:product} by $v_N$. Every Smith exponent $L$ satisfies
\begin{equation}\label{eq:binbound}
              L\le \min\{q,j+\lceil q/N\rceil-1\}.
\end{equation}
Indeed in the cokernel of multiplication by $g^j$ we have $T^q=g^q=0$. Expanding $T=g-X^N$ to the second indicated power also gives zero. In particular $v_N$ exists by applying the proposition to $g(YZ)$.

\begin{lem}\label{lem:bin}
For every $N\ge1$,
\[
              \max\{1/N,1/D\}\le v_N\le 1/N+1/D.
\]
For $N\ge2$ we also have
\begin{equation}\label{eq:step}
              |v_{N-1}-v_N|\le\frac2N\left(\frac1D+\frac2N\right).
\end{equation}
\end{lem}
\begin{proof}
The nonzero Smith exponents are the Jordan lengths for $T$ on
$K[[T,X]]/(X^q,(T+X^N)^j)$. Taking $U=T+X^N$ as coordinate writes the operator as $U-X^N$. For $q\ge N$ the shift by $X^N$ has $N$ chains of lengths $\lfloor q/N\rfloor$ or $\lceil q/N\rceil$. Changing the sign of a shift preserves its Jordan form.

Let $M(j,a)$ be the sum of squares of the lengths in $\pair{j}{a}$. The number of lengths is $\min(j,a)$, their sum is $ja$, and their maximum is at most $j+a-1$. By Cauchy--Schwarz and the maximum bound,
\begin{equation}\label{eq:square}
             ja\max(j,a)\le M(j,a)\le ja(j+a).
\end{equation}
For $a'\le a$, quotienting the second chain gives
\begin{equation}\label{eq:loss}
             0\le M(j,a)-M(j,a')\le2(j+a)j(a-a').
\end{equation}
Indeed, a surjection of modules induces a surjection on each $u^iM/u^{i+1}M$. These dimensions count blocks of length greater than $i$, so each ordered length decreases weakly after padding by zeros. The total length lost is $j(a-a')$, and each difference of squares is at most $2(j+a)$ times the length lost.

By \eqref{eq:loss}, rounding all $N$ lengths down changes the normalized sum by $O_N(1/q)$. The Smith matrix has size $q$, so
\[
                 v_N=\lim_q \frac{DN}{q^3}M(j,\lfloor q/N\rfloor).
\]
Equation \eqref{eq:square} proves the first bounds. To compare $N-1$ with $N$, write $a=\lfloor q/(N-1)\rfloor$ and $a'=\lfloor q/N\rfloor$. Before normalization the difference is
\[
           (N-1)\bigl(M(j,a)-M(j,a')\bigr)-M(j,a').
\]
After multiplication by $D/q^3$ the two nonnegative quantities being subtracted have upper limits at most
\[
       \frac2N\left(\frac1D+\frac1{N-1}\right)
       \quad\text{and}\quad \frac1N\left(\frac1D+\frac1N\right),
\]
respectively, by \eqref{eq:loss} and \eqref{eq:square}. Taking the larger bound and using $1/(N-1)\le2/N$ gives \eqref{eq:step}.
\end{proof}

\subsection{Four or five additional factors}

Choose $(s,T_0)=(5,119)$ or $(4,123)$. Along with the eighteen cubic factors use
\begin{equation}\label{eq:binomials}
        (Y^k Z^2+X_1^{N_1})\prod_{j=2}^{s}(YZ+X_j^{N_j}),
\end{equation}
where $X_1,\ldots,X_s$ are new variables. Thus $A=54+k+s-1$ and $B=55+s$. We first choose the parameters in the numerical right side of \eqref{eq:product}. We then verify \eqref{eq:cap} for all of them at once.

\begin{prop}\label{prop:place}
For every $x\in[T_0,11T_0]$ the parameters in \eqref{eq:binomials} and the eighteen sequences can be chosen so that the full product $G$ satisfies $\dHK(G)=x$. The bounds \eqref{eq:cap} remain valid for every change of the sequences.
\end{prop}
\begin{proof}
In \eqref{eq:product} take the upper endpoint of the coding interval and temporarily set each $v_{N_j}=1/D$. Denote this numerical baseline by $M(k)$. Increasing $k$ by one increases $M(k)$ by $1-B/D\in(0,1)$. For $1\le k\le1354$,
\[
                 k<M(k)<108+k+2s .
\]
Indeed $A+B=108+k+2s$ and the total subtraction from $A+B$ is positive and at most $AB/D+18\cdot9/(pm)<1$ by \eqref{eq:boundV}.

Take the least positive integer $k$ with $M(k)>x$. Since $11T_0\le1353$, this gives
\[
       k_0=T_0-108-2s+1\le k\le1354,\qquad 0<r=M(k)-x<1 .
\]
Here $k_0$ equals $2$ or $8$ respectively. Each choice of a finite $N_j$ lowers the current value by $a_j b_j(v_{N_j}-1/D)$ with the corresponding exponents in \eqref{eq:binomials}. We write $r$ for the excess still to remove after each choice.

First set $N_1=\lfloor2k/r\rfloor+1$. Lemma~\ref{lem:bin} makes the decrease at most $2k/N_1<r$. The new excess is at most
\[
      r-\frac{2k}{N_1}+\frac{2k}{D}
      \le\frac{r^2}{2k+r}+\frac{2k}{D}
      \le\frac1{2k+1}+\frac{2k}{D}.
\]
For each $j=2,\ldots,s-1$ use $N_j=\lfloor1/r\rfloor+1$ with the current $r$. The same argument bounds the new excess by $r^2/(1+r)+1/D$ and keeps it positive. Since the first bound is convex in $k$ and the update is increasing in $r$, uniform upper bounds after each step are
\begin{equation}\label{eq:rec}
 R_1=\max_{k\in\{k_0,1354\}}\left(\frac1{2k+1}+\frac{2k}{D}\right),
 \qquad R_{j+1}=\frac{R_j^2}{1+R_j}+\frac1D .
\end{equation}
For use in checking both coordinates put
\[
               C_s=\frac{54}{pm}+\frac{1354+s}{D}
                       +\frac12+\sum_{i=1}^{s-2}R_i+\frac4D.
\]
The following strict upper bounds follow by substitution in \eqref{eq:rec}. The entries in the last two columns are rounded upwards.
\[
\begin{array}{c|c|c|c|c|c}
 s&T_0& k_0&R_1& D R_{s-1}& C_s\\ \hline
 5&119&2&1/5+4/D&1.206&0.743\\
 4&123&8&1/17+16/D&2.889&0.571
\end{array}
\]
In particular $0<r<3/D$ before the last choice.

Take the least $N=N_s\ge1$ with $v_N-1/D<r$. Such an integer exists by the upper bound in Lemma~\ref{lem:bin}. The lower bound gives $1/N<r+1/D<4/D$, so $N\ge2$. By minimality and \eqref{eq:step}, the remaining excess satisfies
\[
 0<r-(v_N-1/D)\le v_{N-1}-v_N
       \le\frac2N\left(\frac1D+\frac2N\right)<\frac{72}{D^2}.
\]
This choice does not require monotonicity of $v_N$. By \eqref{eq:width} the remaining excess is strictly smaller than $\Lambda$. Proposition~\ref{prop:interval} thus allows us to lower the upper endpoint by exactly that excess.

It remains to justify using the formula for the resulting product. For either sum in \eqref{eq:cap}, take the maximum over Smith exponents and divide by $q$. The cubic factors contribute at most $54/(pm)$. By \eqref{eq:binbound} the $j=\lceil q/D\rceil$ terms from the binomials contribute at most $(1354+s)/D$ in the limit. The first binomial costs at most $1/2$ more, since $k/N_1<1/2$ and $2/N_1<1/k\le1/2$. For the next $s-2$ terms we have $1/N_j<R_{j-1}$, and the last costs less than $4/D$. The upper limit is thus at most $C_s<4/5$ in both coordinates. This is uniform in the sequences, so Proposition~\ref{prop:product} applies.
\end{proof}

\section{Scaling and normality}

Let $G$ be the product in Proposition~\ref{prop:place}. Write $\mathbf U$ for all variables in $G$ other than $Y,Z$. For $\ell=p^a$, $a\ge0$, put
\[
 Y_\ell=Y^\ell(1+Y),\qquad Z_\ell=Z^\ell(1+Z),\qquad
 G_\ell=G(Y_\ell,Z_\ell,\mathbf U^\ell),
 \qquad f_\ell=z^{D\ell}(1+z)+G_\ell ,
\]
where powers of $\mathbf U$ are taken componentwise. The units in this change of variables allow differentiation even when $\ell$ is divisible by the characteristic.

\begin{lem}\label{lem:scale}
In the ambient power series ring $S=K[[z,Y,Z,\mathbf U]]$ one has
$\HK(S/(f_\ell))=\ell\,\dHK(G)$.
\end{lem}
\begin{proof}
Take $q=\ell Q$ with $Q$ a power of $p$. In $K[Y]/Y^q$ the vectors
\[
                Y^i Y_\ell^h,\qquad 0\le i<\ell,\quad 0\le h<Q,
\]
form a basis, since their lowest monomials have distinct degrees $i+\ell h$ covering $0,\ldots,q-1$. The shift by $Y_\ell$ is the direct sum of $\ell$ copies of the ordinary shift of length $Q$. This basis works simultaneously for all the factors using $Y$. Use the analogous basis for $Z$ and separate monomial exponents modulo $\ell$ in the variables $\mathbf U$.

In the $z$-box multiplication by $z^{D\ell}(1+z)$ has the same ranks of all powers as multiplication by $z^{D\ell}$, hence the same nilpotent Jordan form. The latter is $\ell$ copies of multiplication by $z^D$ at width $Q$. As $G_\ell$ is independent of $z$, we can apply this change of basis separately. If there are $d+1$ variables in all, the full multiplication matrix is thus similar to $\ell^{d+1}$ copies of the matrix of $z^D+G$ at width $Q$. Divide the cokernel dimension by $(\ell Q)^d$ and pass to the limit.
\end{proof}

\begin{lem}\label{lem:normal}
For every choice of the sequences and finite positive binomial exponents above, $S/(f_\ell)$ is a normal domain.
\end{lem}
\begin{proof}
A hypersurface in a regular local ring is Cohen--Macaulay, hence satisfies $(S_2)$. Suppose a prime at which the hypersurface is singular has height at most one in the quotient. Its inverse image $\mathfrak p$ in $S$ has height at most two. In the regular local ring $S_{\mathfrak p}$ singularity implies $f_\ell\in\mathfrak p^2 S_{\mathfrak p}$. Thus both formal partial derivatives with respect to $z$ and $Z$ belong to $\mathfrak p$, by the product rule after localization.

Since $p\mid D$, the $z$ derivative is $z^{D\ell}$. It follows that $z\in\mathfrak p$ and $G_\ell\in\mathfrak p$. Choose a factor $H$ of the displayed product $G_\ell$ lying in $\mathfrak p$. Modulo $z$, write the ambient ring as $R[[u]]$, where $u$ is the variable $v$ of the chosen cubic or $X_j$ of the chosen binomial. Then
\[
              H=u^a+H_0,\qquad H_0\in\m_R,\qquad G_\ell=H H_1
\]
with $a\ge1$, $H_0\in R$ and $0\ne H_1\in R$. The quotient $R[[u]]/(H)$ is free of rank $a$ over $R$ by division by a distinguished polynomial. Equivalently, one reduces powers using $u^a=-H_0$, with the remainders converging in the $\m_R$-adic topology.

For each binomial, $\partial_Z H_0$ is nonzero since its $Z$ part is $Z_\ell$ or $Z_\ell^2$ and
\[
           \partial_Z Z_\ell=\ell Z^{\ell-1}(1+Z)+Z^\ell\ne0 .
\]
For a cubic, setting its $x_1=0$ reduces $H_0$ to $(Y_\ell Z_\ell)^3$, again with nonzero $Z$ derivative. Therefore modulo $(z,H)$ the derivative $\partial_Z f_\ell$ equals $(\partial_Z H_0)H_1$, a nonzero element of the domain $R$. By freeness it acts injectively on the quotient. The sequence $z,H,\partial_Z f_\ell$ is regular in $S$ and contained in $\mathfrak p$, contrary to its height. This proves $(R_1)$. Serre's criterion \cite{Stacks} gives normality, and a normal local ring is a domain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The intervals $p^a[T_0,pT_0]$ for $a\ge0$ cover $[T_0,\infty)$. Choose $\ell=p^a$ with $x/\ell\in[T_0,pT_0]$. Apply Proposition~\ref{prop:place} to $x/\ell$ and use the equation $f_\ell$. Lemmas~\ref{lem:scale} and \ref{lem:normal} give the prescribed value and normality. The number of variables is
\[
             18\cdot4+s+2+1=75+s.
\]
The single equation is nonzero and has no linear term, so the complete local ring has dimension $74+s$, embedding dimension $75+s$ and residue field $K$.

Finally fix a jet of order $L$. If all eighteen sequences agree with the chosen ones through a sufficiently large position $n$, the congruence for $\beta_\eta$ following \eqref{eq:arc} keeps $f_\ell$ fixed modulo $\m^{L+1}$. Keep $\ell,k,N_1,\ldots,N_s$ fixed as well. The bounds in Proposition~\ref{prop:place} hold for every continuation. By Proposition~\ref{prop:interval} and Lemma~\ref{lem:scale} the values of these continuations form a closed interval of length $\ell b^{-n}\Lambda>0$. It contains $x$ because the original sequences are among the continuations.
\end{proof}

\end{document}